\documentclass[12pt]{amsart}
\usepackage[margin=1.7cm]{geometry}

\RequirePackage{amsthm,amscd,comment,mathtools}

\usepackage{kantlipsum}
\usepackage[all]{xy}
\usepackage{mathabx}
\usepackage{mathrsfs}
\usepackage{amsmath}
\usepackage{amsfonts}
\usepackage{amssymb}

\IfFileExists{ucmupint.fd}{%
  \DeclareSymbolFont{displayintegrals}{U}{cmupint}{m}{n}
  \DeclareMathSymbol{\displayintop}{\mathop}{displayintegrals}{0}
}{%
  \DeclareSymbolFont{displayintegrals}{U}{euex}{m}{n}
  \DeclareMathSymbol{\displayintop}{\mathop}{displayintegrals}{"52}
}
\newcommand{\dint}{\displayintop\nolimits}

\usepackage{graphicx}
\usepackage{tikz-cd}
\usepackage[colorinlistoftodos]{todonotes}
\usepackage[pagebackref,breaklinks,colorlinks,linkcolor=red,anchorcolor=red,citecolor=blue]{hyperref}
\usepackage{booktabs}

\usepackage{enumitem}

\usepackage{verbatim}
\usepackage{rotating}

\calclayout

\numberwithin{equation}{section}

\theoremstyle{definition}

\newtheorem{definition}{Definition}[section]

\theoremstyle{plain}

\newtheorem{theorem}[definition]{Theorem}
\newtheorem{proposition}[definition]{Proposition}
\newtheorem{corollary}[definition]{Corollary}
\newtheorem{lemma}[definition]{Lemma}

\newtheorem{example}[definition]{Example}

\newcommand{\lead}[1]{\par\addvspace{0.6\baselineskip}\noindent\textbf{#1}\enspace}
\title[Time-Varying Feature Kernels and Training Convergence]%
  {Time-Varying Feature Kernels and a Moving Spectral Threshold for Training Convergence}
\author{\NoCaseChange{jiahong Yu}}
\hypersetup{pdfauthor={jiahong Yu}}

\begin{document}

\begin{abstract}

We study gradient flow for the squared loss in models with a linear readout.
The training error can converge to a strictly positive value even when the current features represent the target exactly at every time.
In a separable Hilbert space, we prove that the limiting error equals both the limit superior of the target energy in the spectral interval $[0,a/(1+t)]$ of the readout kernel and the limit of the averages of this energy over $[T,2T]$, for every $a>0$.
The feature kernel may evolve indefinitely, and we require neither commutativity of the kernels at different times nor a uniform positive spectral gap.
We derive a finite-time ridge approximation bound that retains dissipation in the preceding layers and construct smooth finite-dimensional models of joint training to prove that inverse time is the only power-law threshold valid uniformly over this class and that an ordinary limit cannot in general replace the limit superior.
Finally, we verify the trajectory assumptions for finite-width ReLU networks and give a discrete-time version for full-batch gradient descent.
\end{abstract}
\maketitle

\phantomsection\label{contents}
\tableofcontents
\clearpage

\section{Setting, motivation, and trajectory assumptions}\label{sec:1}

We study deterministic continuous-time training under the squared loss.
We begin with the axioms of the training model.
Section~\ref{sec:1.6} identifies the assumptions on a single trajectory needed for the moving spectral threshold theorem.

\subsection{The learnability axiom}\label{sec:1.1}

Let $\mathcal S$ be a nonempty finite set of feature labels.
For each $s\in\mathcal S$, let the feature space $X_s$ be a finite-dimensional, Hausdorff, second-countable $C^\infty$ manifold, possibly of dimension zero.
Write $\mathcal B_s=\mathcal B(X_s)$ and equip $(X_s,\mathcal B_s)$ with a probability measure $\mu_s$.
Define
\[
X=\prod_{s\in\mathcal S}X_s,\qquad
\mathcal B=\mathcal B(X)=\bigotimes_{s\in\mathcal S}\mathcal B_s,\qquad
\mu=\bigotimes_{s\in\mathcal S}\mu_s .
\]

Equip $X$ with the product smooth structure.
Since each factor has a countable base, open rectangles generate the Borel $\sigma$-algebra of the product manifold.
The measure $\mu$ is the reference product probability measure.
On $(X,\mathcal B)$ we also specify a natural joint probability measure $\nu$, which allows dependence among the features.
If the random input $\xi:\Omega\to X$ on a probability space $(\Omega,\mathcal F,\mathbb P)$ has this joint law, then $\nu=\xi_\#\mathbb P$, that is, $\nu(A)=\mathbb P(\xi\in A)$.

\lead{Learnability axiom ($\mathrm A_\mu$).}
The reference product probability measure $\mu$ and the natural joint probability measure $\nu$ are mutually absolutely continuous.
There are constants $0<c_-\le 1\le c_+<\infty$ and a measurable function $w_0:X\to(0,\infty)$ such that
\[
\boxed{\quad
\mu\ll\nu,\quad \nu\ll\mu,\qquad
d\nu=w_0\,d\mu,\qquad
c_-\le w_0=\frac{d\nu}{d\mu}\le c_+
\quad\mu\text{-a.e.}.\quad}
\]

Thus $\int_X w_0\,d\mu=1$ and $d\mu/d\nu=1/w_0$ holds $\nu$-almost everywhere.

\lead{Scope of the smoothness assumption.}
Only the spaces $X_s$ and $X$ are required to carry smooth structures.
The probability measures need not have densities with respect to volume on the manifolds, and $w_0$ may be discontinuous.
As functions of the input, the target and the network output need only be measurable and square integrable.
Axioms D-1 through D-3 separately specify differentiation with respect to the parameters and the chain rule along training trajectories.

\begin{corollary}[Equivalence of convergence along a fixed training trajectory]\label{thm:1.1}
For any $q\ge1$ and any measurable function $h:X\to\mathbb R^q$, a change of measure gives
\[
c_-\|h\|_{L^2(\mu)}^2
\le \dint_X\|h(x)\|^2w_0(x)\,d\mu(x)
=\|h\|_{L^2(\nu)}^2
\le c_+\|h\|_{L^2(\mu)}^2 .
\]

The measures have the same null sets, so the two $L^2$ spaces consist of the same equivalence classes.
Fix a target $f$ and a single family of network outputs $F_t$, and write $E_t^\lambda=\|f-F_t\|_{L^2(\lambda)}^2$ for $\lambda\in\{\mu,\nu\}$.
Taking $h=f-F_t$ gives
\[
c_-E_t^\mu\le E_t^\nu\le c_+E_t^\mu,\qquad
\boxed{\ E_t^\mu\longrightarrow0\ \Longleftrightarrow\ E_t^\nu\longrightarrow0\ } .
\]
\end{corollary}

We can therefore study training under the reference product measure and transfer convergence results for the same trajectory to the natural joint measure.
The axiom alone does not guarantee successful training.
If we define gradient flows separately under the two measures, then at the same parameter value the two adjoints of the same tangent map $J$ satisfy $J_\nu^*h=J_\mu^*(w_0h)$ because $\langle Jv,h\rangle_\nu=\langle Jv,w_0h\rangle_\mu$.
The two flows may have different velocities, so the comparison alone cannot establish that one converges to the target if and only if the other does.

\subsection{The reference probability measure, target, and loss}\label{sec:1.2}

On the reference product probability space of Section~\ref{sec:1.1}, fix an output dimension $q\ge1$ and set
\[
\mathcal H=L^2(X,\mathcal B,\mu;\mathbb R^q),\qquad
\langle u,v\rangle_\mu=\dint_X\langle u(x),v(x)\rangle_{\mathbb R^q}\,d\mu(x).
\]

Given a target $f\in\mathcal H$ and a network output $F_\theta\in\mathcal H$, define
\[
r_\theta=f-F_\theta,\qquad
E(\theta)=\dint_X\|r_\theta(x)\|^2\,d\mu(x),\qquad
\mathcal L(\theta)=\tfrac12 E(\theta).
\]

Thus $E(\theta_t)\to0$ means that $F_{\theta_t}\to f$ in $L^2(\mu)$.
We compute the training inner product, the adjoints $J_\theta^*,B_\theta^*$, and the gradient flow with respect to the fixed measure $\mu$.

\lead{Labeled observations.}
If the label $Y$ is square integrable and the target is the regression function determined by $f(\xi)=\mathbb E_{\mathbb P}[Y\mid\sigma(\xi)]$, then $f\in L^2(\nu)$ and, by Corollary~\ref{thm:1.1}, $f\in L^2(\mu)$ as well.
Since $Y-f(\xi)$ is orthogonal to all square-integrable functions of the input and $1/w_0$ is bounded, we can expand the square and change measure to obtain
\[
\frac12\mathbb E_{\mathbb P}
\frac{\|Y-F_\theta(\xi)\|^2}{w_0(\xi)}
=
\frac12\mathbb E_{\mathbb P}
\frac{\|Y-f(\xi)\|^2}{w_0(\xi)}
+\mathcal L(\theta).
\]

The first term on the right is independent of the trainable parameters.
The weighted population objective generates the gradient flow under the reference probability measure.
Removing the weight changes the excess squared error to $\|f-F_\theta\|_{L^2(\nu)}^2$.

\lead{Scope of the results.}
The dynamical results in Sections~\ref{sec:1.6}--\ref{sec:4} also apply to an arbitrary separable real Hilbert space with a given target $f$.
Assumption~A in Section~\ref{sec:1.6} concerns a single trajectory.
The learnability axiom $\mathrm A_\mu$ transfers convergence results for that trajectory to the natural joint measure.

\subsection{Architecture and the chain rule}\label{sec:1.3}

\lead{Axiom D-1 (Parameters and the forward map).}
Fix a separable real Hilbert space $\Theta$ of parameters, an initial value $\theta_0$, and a map $F:\Theta\to\mathcal H$, $\theta\mapsto F_\theta$.
We include only trainable coordinates in $\Theta$ and treat fixed parameters as part of $F$.
Use the Frobenius inner product for matrices and the Euclidean inner product for vectors, with distinct blocks orthogonal to each other.
Let $J_\theta:\Theta\to\mathcal H$ be a bounded linear tangent map, equal to the Fr\'echet derivative $DF(\theta)$ wherever that derivative exists.
The adjoint is uniquely determined by
\[
\langle J_\theta v,h\rangle_{\mathcal H}
=\langle v,J_\theta^*h\rangle_\Theta
\qquad(v\in\Theta,\ h\in\mathcal H).
\]

When the final layer is a linear readout with its own trainable coordinates, write $\Theta=\Theta_{\mathrm{pre}}\oplus\mathcal G$ and $\theta=(p,c)$, where $p$ denotes the parameters of the preceding layers and $c$ the readout coefficients.
We require
\[
F_{(p,c)}=B(p)c,\qquad
J_\theta(\delta p,\delta c)=J'_\theta\delta p+B(p)\delta c .
\]

Here $B(p):\mathcal G\to\mathcal H$ is bounded and linear.
For a scalar-output network with an affine final layer, we can append the constant $1$ to the hidden features and include the bias in $c$.
Along the trajectory in question, we require that $J_t=J_{\theta_t}$ and, when used, $B_t=B(p_t)$ be strongly measurable on each fixed vector and bounded in operator norm on compact time intervals.

\lead{Axiom D-2 (Chain rule along a trajectory).}
For each locally absolutely continuous parameter curve under consideration, we require that $F_t=F_{\theta_t}$ also be locally absolutely continuous and that, for almost every time,
\[
\dot F_t=J_t\dot\theta_t .
\]

A continuously differentiable forward map satisfies this condition.
At a ReLU kink, one must specify the choice of gate derivative and verify the identity above.
A chain rule along a single curve does not imply the existence of a Fr\'echet derivative acting on all parameter directions at that point.

\subsection{Gradient flow and dissipation}\label{sec:1.4}

At a point of differentiability, the gradient is the Riesz representative of the differential of the loss under the parameter inner product.
For every direction $v$,
\[
D\mathcal L(\theta)[v]=-\langle r_\theta,J_\theta v\rangle_{\mathcal H}
=\langle -J_\theta^*r_\theta,v\rangle_\Theta .
\]

\lead{Axiom D-3 (Definition of gradient flow).}
A gradient flow starting at $\theta_0$ is a locally absolutely continuous curve on $[0,T_*)$ that satisfies D-2, has initial value $\theta(0)=\theta_0$, and obeys
\[
\boxed{\ \dot\theta_t=J_t^*r_t,\qquad r_t=f-F_t\ }\quad\text{almost everywhere}.
\]

Equivalently, $\theta_t=\theta_0+\int_0^t J_s^*r_s\,ds$, where the integral is a Bochner integral.
At points of differentiability, this is precisely $\dot\theta_t=-\nabla_\Theta\mathcal L(\theta_t)$.
In the nonsmooth case, the equation uses the specified gates, and existence and uniqueness of solutions require separate verification.
A solution is global if $T_*=\infty$.

\lead{Immediate consequence.}
Axioms D-2 and D-3 give $\dot r_t=-J_tJ_t^*r_t$.
Taking the inner product with the residual yields $\frac12\dot E_t=-\|J_t^*r_t\|_\Theta^2$, where $E_t=E(\theta_t)$.
Consequently,
\[
E_t+2\dint_s^t\|\dot\theta_u\|_\Theta^2\,du=E_s
\qquad(0\le s\le t<T_*).
\]

Along a global solution the error is nonincreasing and has a limit $E_\infty\ge0$.
The identity by itself guarantees neither $E_\infty=0$ nor convergence of the parameters.

\lead{The readout kernel and the full tangent kernel.}
When the readout decomposition in D-1 holds, projecting D-3 onto the coordinates of the preceding layers and the readout, respectively, gives
\[
\dot p_t=(J'_t)^*r_t,\qquad \dot c_t=B_t^*r_t,\qquad
H_t:=J_tJ_t^*=J'_t(J'_t)^*+B_tB_t^*\succeq K_t:=B_tB_t^* .
\]

Hence $-\dot E_t/2=\|\dot p_t\|^2+\|\dot c_t\|^2$.
When only the readout is trained, $p$ is fixed, $B$ is independent of time, and the residual satisfies $\dot r_t=-BB^*r_t$.
Under joint training, the full tangent kernel controls total dissipation, and the readout kernel accounts for the contribution of the final layer.
Section~\ref{sec:4.3} specifies the discrete update and its descent condition separately.

\subsection{Why the current feature space is insufficient}\label{sec:1.5}

Given a feature operator $B_t$, the distance $\operatorname{dist}(f,\operatorname{ran}B_t)$ measures how small the error can be made by reoptimizing the final-layer coefficients at that time.
The squared speed of the actual gradient flow has a finite integral over time.
If the coefficients needed to represent a direction grow too quickly, training can fail even when this distance is always zero.

Jacot, Gabriel, and Hongler~\cite{jacot2018ntk} studied the neural tangent kernel and spectral decay for a fixed kernel.
Dou and Liang~\cite[Theorem~3.1]{dou2021adaptive} characterized the output at stationarity by a projection onto an adaptive kernel space.
Chen~\cite[Section~6.4]{chen2023ladders} analyzed kernels that evolve during training.
Ali, Kolter, and Tibshirani~\cite{ali2019early} compared gradient flow time with the reciprocal of the ridge regularization parameter in linear least squares.
We ask whether the spectral projections of successive feature kernels determine the limiting error when the existence of a limiting kernel is unknown.

\begin{example}[Exact representability at every time without convergence]\label{thm:1.2}
On $X=\mathbb R$, let $\mu$ be a probability measure symmetric about zero with $\mu(\{0\})=0$ and $\int x^2\,d\mu(x)=1$.
Take the target $f(x)=x$ and the network
\[
F_\theta(x)=b+a_1[w_1x]_++a_2[w_2x]_+ .
\]

Consider Euclidean gradient flow for half the mean squared error.
Start from $w=(u_0,-u_0),a=(-u_0,u_0),b=0$ with $u_0>0$.
Since each half-line contributes $1/2$ to the second moment, substitution into the gradient equations gives $\dot b=0$ and $\dot a_1=-\dot w_1=u(1+u^2)/2$, with the opposite signs for the second unit.
The parameters therefore retain this form, with
\[
\dot u=-u(1+u^2)/2,\qquad F_t(x)=-u(t)^2 x,\qquad E_t=(1+u(t)^2)^2 .
\]

The scalar equation gives $0<u(t)\le u_0e^{-t/2}$.
At every finite time, $x=([ux]_+-[-ux]_+)/u$, yet $E_t\to1$.
The operator whose columns are the constant feature and the two hidden features satisfies $B_tB_t^* f=u(t)^2 f/2$.
The threshold introduced below eventually places this direction in the low spectral subspace.
\end{example}

\subsection{Trajectories and the two kernels}\label{sec:1.6}

With the notation of Section~\ref{sec:1}, set $L_t=\mathcal L(\theta_t)=E_t/2$.
We now reduce the assumptions on the entire network to conditions along a given global trajectory.
Assumption~A allows the readout coefficients to be functions of the parameters.
Assumption~B corresponds to the networks in Axiom D-1 with separate readout coordinates.

\lead{Assumption A.}
The parameters $\theta_t$ and the output $F_t$ are locally absolutely continuous on $[0,\infty)$.
The operators $J_t:\Theta\to\mathcal H$ and $B_t:\mathcal G\to\mathcal H$ are strongly measurable on each fixed vector and locally bounded in operator norm.
For almost every time,
\begin{equation}\label{eq:1.1}
\dot\theta_t=J_t^*r_t,\qquad \dot F_t=J_t\dot\theta_t,\qquad
K_t:=B_tB_t^*\preceq H_t:=J_tJ_t^* .
\end{equation}

There exist a measurable family of coefficients $c_t\in\mathcal G$ and a constant $C_0<\infty$ such that, for every $t$, we have $F_t=B_tc_t$ and $\|c_t\|\le C_0(1+\|\theta_t\|)$.
We interpret the operator order in the sense of quadratic forms.
The representation at every time is needed for the ordinary limit superior.
If $c_t$ is not a separate block of parameter coordinates, the identity $F_t=B_tc_t$ alone does not imply $K_t\preceq H_t$, so this operator inequality must be verified separately.

\lead{Assumption B.}
In addition to Assumption~A, require $\theta=(p,c)\in\Theta_{\mathrm{pre}}\oplus\mathcal G$, $F=B(p)c$, and $J=[J',B]$, with the orthogonal direct sum inner product.
Then $\dot c=B^*r$, $\dot p=(J')^*r$, and $H=K+J'(J')^*$.
The preceding layers may be nonlinear.
A feature map $\phi_p\in L^2(\mu;\mathcal G)$ gives
\[
(B(p)c)(x)=\langle c,\phi_p(x)\rangle,\qquad
B(p)^*h=\dint h(x)\phi_p(x)\,d\mu(x).
\]

The Cauchy--Schwarz inequality ensures that the Bochner integral exists.
Parseval's identity and monotone convergence give $\|B(p)\|_{\mathrm{HS}}^2=\int\|\phi_p\|^2d\mu$, so in this example $B(p)$ is compact and $\|B(p)\|_{\mathrm{op}}\le\|\phi_p\|_2$.
Substitution into the adjoint formula yields the integral kernel $k_p(x,x')=\langle\phi_p(x),\phi_p(x')\rangle$.
If $p\mapsto\phi_p$ is differentiable as a map into $L^2$, the differentiation rule for continuous bilinear maps gives $J'\delta p=\langle c,D\phi_p[\delta p]\rangle$.
In general, we can assert only that $\overline{\operatorname{ran}K}=\overline{\operatorname{ran}B}$, since both orthogonal complements equal $\ker B^*$.
For example, in $\ell^2$ with $B=\operatorname{diag}(1/j)$, the vector $(j^{-2})_j$ belongs to $\operatorname{ran}B$ but does not belong to $\operatorname{ran}BB^*$.

\begin{lemma}[Dissipation and growth]\label{thm:1.3}
Under Assumption~A, $E_t$ is nonincreasing, converges to some $E_\infty\ge0$, and satisfies
\begin{equation}\label{eq:1.2}
\begin{gathered}
\dot E_t=-2\|\dot\theta_t\|^2=-2\langle r_t,H_tr_t\rangle,\\
\dint_T^\infty\|\dot\theta_t\|^2dt=(E_T-E_\infty)/2,\quad
\|c_t\|=o(\sqrt{1+t}).
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Differentiating the squared norm of the residual and substituting \eqref{eq:1.1} gives the first identity, and integration gives the second.
For fixed $T<t$,
\[
\|\theta_t\|\le\|\theta_T\|+\sqrt{t-T}\left(\dint_T^\infty\|\dot\theta_s\|^2ds\right)^{1/2}.
\]

Divide by $\sqrt{1+t}$ and let $t\to\infty$ first and then $T\to\infty$.
The growth condition on the coefficients gives the conclusion.
\end{proof}

\section{Moving thresholds and the limiting error}\label{sec:2}

\begin{theorem}\label{thm:2.1}
Suppose that Assumption~A holds and that $\tau(t)$ is a measurable function satisfying $0<a\le(1+t)\tau(t)\le b<\infty$.
Set
\[
P_t=\mathbf{1}_{[0,\tau(t)]}(K_t),\quad Q_t=I-P_t,\quad
U_t=\operatorname{ran}Q_t,\quad D_t=\|P_t f\|^2=\operatorname{dist}(f,U_t)^2 .
\]
Then
\begin{equation}\label{eq:2.1}
\boxed{E_\infty=\limsup_{t\to\infty}D_t
=\lim_{T\to\infty}\frac1T\dint_T^{2T}D_t\,dt.}
\end{equation}

In particular, $F_t\to f$ if and only if $D_t\to0$.
The high spectral subspace $U_t$ lies in the range $\operatorname{ran}B_t$ itself, even if that range is not closed.
\end{theorem}

\begin{proof}
Separability ensures that the adjoints are strongly measurable on each fixed vector, as one sees by expanding in an orthonormal basis and taking partial sums.
Approximation by simple functions shows that applying the operators to measurable vector-valued functions preserves measurability.
Thus $K_t$ is strongly measurable.
For the operator $(1/\tau(t))K_t$, approximate $\mathbf{1}_{[0,1]}$ pointwise by uniformly bounded continuous functions and then approximate each continuous function uniformly by polynomials on locally bounded spectral intervals.
The spectral theorem and dominated convergence imply that $P_t$ is strongly measurable.
Set $\psi_t(x)=\mathbf{1}_{\{x>\tau(t)\}}/x$, with value zero at the origin.
The range inclusion follows from $Q_t=B_t B_t^*\psi_t(K_t)$.

On the low spectral subspace,
\[
\|P_tB_t\|^2=\|P_tK_tP_t\|\le\tau(t),\qquad
\|P_tF_t\|\le\sqrt{b/(1+t)}\,\|c_t\|\to0.
\]

On the high spectral subspace, \eqref{eq:1.1} gives, almost everywhere,
\[
\tau(t)\|Q_t r_t\|^2\le\langle r_t,K_tr_t\rangle\le\|\dot\theta_t\|^2.
\]

Dividing by $a$ and integrating from zero to infinity yields $\int_0^\infty\|Q_t r_t\|^2(1+t)^{-1}dt\le(E_0-E_\infty)/(2a)$.
Consequently, for $T\ge1$,
\[
\frac1T\dint_T^{2T}\|Q_t r_t\|^2dt\le
\frac3a\dint_T^{2T}\|\dot\theta_t\|^2dt\longrightarrow0.
\]

Finally, setting $\delta_t=D_t-\|P_t r_t\|^2$ gives
\begin{equation}\label{eq:2.2}
|\delta_t|\le(\|f\|+\sqrt{E_0})\|P_tF_t\|,\qquad
D_t=E_t-\|Q_tr_t\|^2+\delta_t .
\end{equation}

The limit superior is at most $E_\infty$, and the interval averages converge to $E_\infty$.
Since each interval average is at most the supremum over that interval, we obtain the reverse inequality.
By nonnegativity, the spectral energy tends to zero if and only if the training error does.
\end{proof}

\lead{Error under the natural joint measure.}
In Theorem~\ref{thm:2.1}, if the gradient flow is defined using $\mu$ and $\mathrm A_\mu$ holds, then along this flow
\[
E_t^\nu\to0
\quad\Longleftrightarrow\quad
\left\|\mathbf{1}_{[0,\tau(t)]}(B_tB_{t,\mu}^*)f\right\|_{L^2(\mu)}^2\to0 .
\]

By Corollary~\ref{thm:1.1}, the left-hand side is equivalent to $E_t^\mu\to0$, so the claim follows from Theorem~\ref{thm:2.1}.
The kernel, spectral projection, and norm on the right are all computed in the reference space.

\begin{corollary}[When the ordinary limit exists]\label{thm:2.2}
Under Assumption~A, if $(1+t)\|B_t^*r_t\|^2\to0$, then $D_t\to E_\infty$.
The hypothesis applies to all sufficiently late times.
Indeed, on the high spectral subspace one can use $\langle r_t,K_tr_t\rangle=\|B_t^*r_t\|^2$ directly and then apply \eqref{eq:2.2}.
For example, if the squared speed of a smooth flow is eventually nonincreasing, then $t\|\dot\theta_t\|^2\le2\int_{t/2}^t\|\dot\theta_s\|^2ds\to0$, so the condition holds whenever \eqref{eq:1.1} holds pointwise.
\end{corollary}

\begin{corollary}[Continuous spectral weights]\label{thm:2.3}
For $s=1+t$ and $\gamma>0$, define
\begin{equation}\label{eq:2.3}
R_t(\gamma)=\inf_h\{\|f-B_th\|^2+\gamma\|h\|^2/s\}
=\langle f,(I+sK_t/\gamma)^{-1}f\rangle .
\end{equation}

This quantity and $D_t$ have the same limit superior and the same limit of their interval averages.
\end{corollary}

\begin{proof}
The normal equation has the unique solution $(s/\gamma)B_t^*(I+sK_t/\gamma)^{-1}f$, and substitution gives the identity.
Write $A=(I+sK_t/\gamma)^{-1/2}$.
The spectral calculus gives $\|AB_t\|^2\le\gamma/s$, so $\|AF_t\|\to0$.
Moreover,
\[
0\le E_t-\|Ar_t\|^2
=\langle r_t,(I-A^2)r_t\rangle
\le(s/\gamma)\|\dot\theta_t\|^2
\]
for almost every time.
As in \eqref{eq:2.2}, we have $\|Af\|^2-\|Ar_t\|^2=o(1)$, and averaging the nonnegative difference over the interval proves the claim.
\end{proof}

\section{Finite-time estimates and instantaneous decay rates}\label{sec:3}

\begin{theorem}[A ridge approximation bound retaining dissipation in the preceding layers]\label{thm:3.1}
Suppose that Assumption~B holds.
Let $s=1+t$, $M_t=I+2sK_t$, $z_t=M_t^{-1}f$, and $\|x\|_M^2=\langle x,Mx\rangle$.
Then
\begin{equation}\label{eq:3.1}
\begin{aligned}
&(1+T)E_T+\|c_T\|^2\\
&\quad+\dint_0^T\left(2(1+t)\|\dot p_t\|^2+\|r_t-z_t\|_{M_t}^2\right)dt\\
&=E_0+\|c_0\|^2+\dint_0^T R_t(1/2)\,dt .
\end{aligned}
\end{equation}
\end{theorem}

\begin{proof}
Since $\dot c=B^*r$ and $Bc=f-r$, we have
\[
\begin{aligned}
\frac{d}{dt}(sE+\|c\|^2)
&=E-2s(\|\dot p\|^2+\|B^*r\|^2)+2\langle f-r,r\rangle\\
&=2\langle f,r\rangle-\langle r,M_t r\rangle-2s\|\dot p\|^2\\
&=\langle f,M_t^{-1}f\rangle-\|r-z_t\|_{M_t}^2-2s\|\dot p\|^2 .
\end{aligned}
\]

Integrating and using \eqref{eq:2.3} gives the result.
This calculation avoids differentiating the optimal readout.
\end{proof}

Under Assumption~A, if $c$ is locally absolutely continuous and $\dot c=B^*r$, the same calculation gives \eqref{eq:3.1} with $\|\dot p\|^2$ replaced by the nonnegative difference $\|\dot\theta\|^2-\|B^*r\|^2$.
Dropping the nonnegative integral on the left and using $R_t(1/2)\le R_t(1)$ recovers a looser finite-time upper bound.
If $R_t(1/2)\le R$ holds uniformly, then $E_T\le R+(E_0+\|c_0\|^2)/(1+T)$.

If at each time some choice of readout coefficients satisfies $\|h\|\le A$ and $B_th=f$, then
\[
E_T\le\frac{E_0+\|c_0\|^2+(A^2/2)\log(1+T)}{1+T}.
\]

If $R_t(1/2)\le C(1+t)^{-\alpha}$ with $0<\alpha<1$, the same argument gives $E_T=O((1+T)^{-\alpha})$.
These results require control of the approximation power of the features along the trajectory.

\begin{proposition}[Spectral gap condition]\label{thm:3.2}
Under Assumption~A, write $S_t=\overline{\operatorname{ran}B_t}$ and $d_t=\operatorname{dist}(f,S_t)$.
If $K_t\succeq\lambda_t\Pi_{S_t}$, where $\lambda_t\ge0$ is locally integrable, then
\[
\dot E_t\le-2\lambda_t(E_t-d_t^2).
\]

When $E_0>0$,
\begin{equation}\label{eq:3.2}
E_T\le E_0\exp\left[-2\dint_0^T\lambda_t(1-d_t^2/E_t)\,dt\right].
\end{equation}

If $\int_0^\infty\lambda_t\,dt=\infty$, then $E_t\to0$ if and only if $d_t\to0$.
\end{proposition}

\begin{proof}
Since $\Pi_{S_t}=\mathbf{1}_{(0,\infty)}(K_t)$ and $F_t\in S_t$, we have $\|\Pi_{S_t}r_t\|^2=E_t-d_t^2$.
The differential inequality follows from \eqref{eq:1.2}.
Local boundedness and the estimate $\dot E_t\ge-2\|J_t\|^2 E_t$ ensure that an initially positive error stays positive at every finite time, so we may divide by $E_t$ and integrate.
If $d_t^2\le\varepsilon$ eventually, an integrating factor applied to $E_t-\varepsilon$ gives $\limsup E_t\le\varepsilon$.
The converse follows from $d_t^2\le E_t$.
\end{proof}

In particular, under Assumption~B, the normalized residual $u_t=r_t/\sqrt{E_t}$ satisfies
\[
-\tfrac12(\log E_t)'=\langle u_t,H_tu_t\rangle
=\langle u_t,K_tu_t\rangle+\|(J'_t)^*u_t\|^2 .
\]

To bound the total rate from both sides by spectral estimates, we use $H_t$.
If $P=\mathbf{1}_{[0,\xi]}(H_t)$ and $0\le\xi\le\Lambda=\|H_t\|$, the orthogonal spectral decomposition gives
\[
\xi\|(I-P)u_t\|^2\le-\tfrac12(\log E_t)'
\le\Lambda-(\Lambda-\xi)\|Pu_t\|^2 .
\]

If $\operatorname{ran}P\subseteq C_-$ and $\operatorname{ran}(I-P)\subseteq C_+$, the distances from the normalized residual to these two sets are bounded above by $\|(I-P)u_t\|$ and $\|Pu_t\|$, respectively, and we can substitute these distances into the preceding bounds.
If this yields locally integrable rate bounds $\ell_t\le-\tfrac12(\log E_t)'\le h_t$, then
\[
E_0 e^{-2\dint_0^T h_t\,dt}\le E_T\le E_0 e^{-2\dint_0^T\ell_t\,dt}.
\]

In particular, if from time $T_0$ onward we have $d_t=0,\lambda_t\ge\lambda>0$, then \eqref{eq:3.2} gives $E_T\le E_{T_0}e^{-2\lambda(T-T_0)}$.

\begin{proposition}[Training only the readout with fixed features]\label{thm:3.3}
Suppose that $B$ is fixed and $\dot c=B^*(f-Bc)$.
Then $r_t=e^{-tK}r_0$ with $K=BB^*$, and $E_\infty=d^2=\operatorname{dist}(f,\overline{\operatorname{ran}B})^2$.
If $E_0>d^2$, let $\zeta$ be the scalar spectral measure of $r_0$ restricted to $(0,\|K\|]$ and extended by zero to the real line.
Then
\[
E_t-d^2=\dint e^{-2tx}d\zeta(x),\qquad
-\tfrac12(\log(E_t-d^2))'\downarrow\inf\operatorname{supp}\zeta .
\]
\end{proposition}

\begin{proof}
The semigroup formula follows from $\dot r=-Kr$, and dominated convergence gives the projection of the initial residual onto the null space as the limit.
Differentiating the integral shows that minus one half of the logarithmic derivative is the mean under weights proportional to $e^{-2tx}d\zeta$, and the derivative of this mean is minus twice the variance, so the excess error is log-convex.
Let $b$ be the infimum of the support. Then $[b,b+\varepsilon/2]$ has positive mass, and the relative weight above $b+\varepsilon$ is at most a constant times $e^{-t\varepsilon}$.
Since the spectrum is bounded, letting $\varepsilon\downarrow0$ proves the claim.
If $\zeta$ is concentrated on $[\lambda,\Lambda]$, we can bound the integrand by its minimum and maximum to obtain
\[
(E_0-d^2)e^{-2\Lambda t}\le E_t-d^2\le (E_0-d^2)e^{-2\lambda t}.
\]

In finite dimensions the limiting rate equals the smallest positive eigenvalue of the kernel operator only if the initial residual excites the slowest mode.
\end{proof}

\section{Sharpness, verification for finite-width networks, and discrete descent}\label{sec:4}

\subsection{Uniqueness of the exponent and necessity of the limit superior}\label{sec:4.1}

We now study universality over the class of smooth finite-dimensional models with a linear readout that satisfy Assumption~B.
Write
\[
D_t^{(p,a)}=\|\mathbf{1}_{[0,a(1+t)^{-p}]}(K_t)f\|^2.
\]

\begin{theorem}\label{thm:4.1}
For each fixed $a>0$, if every joint training trajectory in this class is to satisfy $E_\infty=\limsup_t D_t^{(p,a)}$, then necessarily $p=1$.
Even when $p=1$, one can choose $a>0$ and a smooth trajectory such that $D_t^{(1,a)}$ has no ordinary limit.
\end{theorem}

\begin{proof}
\textit{Thresholds that decay too slowly.}
Suppose $p<1$.
Choose a positive integer $m$ with $m/(m+1)>p$, and consider the globally defined polynomial model $F=c(w^m,w^{m+1})$ with target $f=(1,0)$.
Take $w_0\in(0,1)$ and $c_0=w_0^{-m}$.
The inequality
\[
E=(1-cw^m)^2+c^2w^{2m+2}\le E_0=w_0^2<1
\]
shows that $cw^m$ lies between two positive constants.
Consequently, the parameters $w,c$ remain positive and $w$ is bounded above.
The gradient field is locally Lipschitz, and the dissipation estimate bounds the parameters on finite time intervals, so the solution exists globally.
Setting $A=c^2-w^2/m$ and differentiating directly gives
\[
A'=2c^2w^{2m+2}/m,\qquad
\frac{\dot w}{mc w^{m-1}}=1-cw^m-\frac{m+1}{m}(cw^m)w^2 .
\]

If $A$ were bounded above, then $c$ would be bounded above as well, forcing the parameters $w,c$ to stay bounded away from zero and giving $A'$ a strictly positive lower bound, a contradiction.
It follows that $A\to\infty$, $w\to0$, $c^2\sim A$, and $A'\asymp A^{-1/m}$, where $\asymp$ denotes two-sided comparison up to positive constant factors.
Integrating the derivative of $A^{1+1/m}$ gives $A\asymp t^{m/(m+1)}$.
The denominator $mc w^{m-1}$ tends to infinity, and \eqref{eq:1.2} gives a subsequence along which $\dot w\to0$ and hence $cw^m\to1$, so $E_\infty=0$, whereas $\|K_t\|\asymp t^{-m/(m+1)}$.
Eventually the entire spectrum of the kernel lies in the low spectral interval, and $D_t^{(p,a)}=1$.

\textit{Thresholds that decay too quickly and oscillations at the critical exponent.}
We use a single family of models with a two-dimensional output, a two-dimensional readout, and one parameter in the preceding layer.
We first construct a curve and then verify that it solves the autonomous gradient flow equation.
Let $s$ denote time shifted by a constant, and choose $0<\beta<1$, $b=(1+\beta)/2$, and $d=b^2+1/4$.
Take a smooth positive function $y$ satisfying
\begin{equation}\label{eq:4.1}
y(s)\sim s^{-\beta},\qquad -y'(s)\ge\beta s^{-1-\beta}.
\end{equation}

Take $f=(1,1)^\top$.
For all sufficiently large $s\ge s_0$, set
\[
\begin{aligned}
r&=(b y,1+y/2)^\top,\quad F=f-r=(1-b y,-y/2)^\top,\\
E&=\|r\|^2=1+y+d y^2,\qquad
\langle F,r\rangle=\beta y/2-dy^2,\\
R^2&=1+\dint_{s_0}^{s}\big(\beta y(v)-2d y(v)^2\big)\,dv .
\end{aligned}
\]

Here $y$ decreases to zero, so $E$ tends to one from above.
Increasing $s_0$ if necessary makes the integrand positive throughout.
The positive square root $R$ satisfies $RR'=\langle F,r\rangle$.
Since the integrand is asymptotic to $\beta s^{-\beta}$ and the integral of the latter diverges, $R^2\sim\beta s^{1-\beta}/(1-\beta)$.
Let $e=(\cos\omega,\sin\omega)^\top$ and $e_\perp=(-\sin\omega,\cos\omega)^\top$, and put
\[
h=\sqrt{-y'/8},\quad \omega'=h/R,\quad c=Re,\qquad
B_s=\frac{F e^\top}{R}+\frac{h\, r e_\perp^\top}{E}.
\]

The initial angle is arbitrary.
Then $B_sc=F$ and $c'=R'e+h e_\perp=B_s^\top r$.
Set
\[
x'=\sqrt{-E'/2-\|c'\|^2}
=\sqrt{(3/8+dy)(-y')-(R')^2}.
\]

By $(R')^2=\langle F,r\rangle^2/R^2\sim\beta(1-\beta)s^{-1-\beta}/4$ and \eqref{eq:4.1}, the limit inferior of the radicand divided by $s^{-1-\beta}$ is at least $\beta(1/8+\beta/4)>0$.
Thus $x$ is strictly increasing and tends to infinity.
For a sufficiently late starting time $s_1$, define $B(x(s))=B_s$ on the image of the interval $s\ge s_1$.
Since the formulas are smooth on both sides of $s_1$ and $x'>0$, a smooth cutoff in a small neighborhood to the left extends the matrix-valued function to the entire real line.

Differentiating the model $\mathcal F(x,c)=B(x)c$ along the curve yields
\[
x'\langle r,B'(x)c\rangle
=\langle r,F'\rangle-\langle B_s^\top r,c'\rangle
=-E'/2-\|c'\|^2=(x')^2.
\]

Since $x'>0$, we can divide by this factor to obtain the equation for the preceding layer, and we have already verified the readout equation.
Thus, with time variable $t=s-s_1$, the curve is indeed the Euclidean gradient flow for joint training of $x,c$, with $E_\infty=1$.

Write $K_s=B_s B_s^\top$.
In the orthonormal readout basis $e,e_\perp$, the two columns of $B_s$ are $F/R$ and $h r/E$.
Since $F\to(1,0)^\top$ and $r\to(0,1)^\top$, the cosine $\rho=\langle F,r\rangle/(\|F\|\sqrt E)$ of the angle between the columns tends to zero.
If their lengths are $l_1,l_2$ and the cosine of their angle is $\rho$, then for any real coefficients $u,v$ the squared norm of the linear combination is at least $(1-|\rho|)(l_1^2u^2+l_2^2v^2)$.
Consequently,
\[
(1-|\rho|)\min\{\|F\|^2/R^2,h^2/E\}\le\lambda_{\min}(K_s)
\le\min\{\|F\|^2/R^2,h^2/E\}.
\]

When $p>1$, take $\beta<\min(1,p-1)$ and $y=s^{-\beta}$.
In this case $\|F\|^2/R^2\sim(1-\beta)s^{\beta-1}/\beta$ and $h^2/E\sim(\beta/8)s^{-1-\beta}$, so the smallest eigenvalue has order $s^{-1-\beta}$ and eventually exceeds $a(1+t)^{-p}$.
Thus $D_t^{(p,a)}=0$, which contradicts the proposed identity because $E_\infty=1$.

Finally, take $\beta=1/2$.
Choose a nonnegative smooth function $\chi$ supported in $(-1/4,1/4)$ with $\chi(0)=1$.
Set
\[
y(s)=s^{-1/2}+\dint_s^\infty\sum_{j=1}^\infty
\frac{\chi(v-2^j)}{v}\,dv .
\]

The entire correction term is $O(s^{-1})$, and differentiation gives a locally finite sum at each point, so \eqref{eq:4.1} holds.
At the times $s=2^j$, we have $s\|F\|^2/R^2\to\infty$ and $s h^2/E\to1/8$, so taking $a=1/32$ gives $D_t^{(1,a)}=0$ eventually along this subsequence.
Yet Theorem~\ref{thm:2.1} gives a limit superior of one.
\end{proof}

These counterexamples establish worst-case behavior over the entire class of smooth models with a linear readout.
Stronger conclusions may hold for particular activations or initializations.

\subsection{Verification for finite-width networks}\label{sec:4.2}

In this subsection, write $\mathbb E_\mu h=\int_X h\,d\mu$.
Let $z\in L^2(\mu;\mathbb R^{m_0})$ and consider a network with hidden layers $h_j=[u_j]_+$, where $u_j=W_jh_{j-1}+b_j$ and $h_0=z$, and with scalar output $F=W_Lh_{L-1}+b_L$.
The parameter inner product is the sum of the Frobenius inner products on the weight matrices and the Euclidean inner products on the biases.
Set $g_L=1$ and
\[
g_j=\mathbf{1}_{\{u_j>0\}}\odot(W_{j+1}^\top g_{j+1}).
\]

Define $J_j(\Delta W,\Delta b)=g_j^\top(\Delta W h_{j-1}+\Delta b)$ and form $J$ by concatenating these blocks in a row.
At zero one may also make a bounded measurable choice of gate value, and the norm estimates below assume that the gates take values in $[0,1]$.

\begin{proposition}\label{thm:4.2}
Given a global, locally absolutely continuous parameter trajectory solving $\dot\theta=J^*r$, the network above satisfies Assumption~B, and
\[
J_j^*v=(\mathbb E_\mu[v g_j h_{j-1}^\top],\mathbb E_\mu[v g_j]),\quad
\|J_j^*\|\le\prod_{i>j}\|W_i\|_{\mathrm{op}}\,(1+\|h_{j-1}\|_2^2)^{1/2}.
\]
\end{proposition}

\begin{proof}
Integrability follows by applying $\|h_j\|_2\le\|W_j\|\|h_{j-1}\|_2+\|b_j\|$ layer by layer together with the pointwise product bound on the backpropagated sensitivities.
Pairing with a perturbation gives the adjoint, and the Cauchy--Schwarz inequality gives the norm bound.
On a bounded parameter ball, induction over the layers bounds the pointwise change in each layer's output by a constant times $(1+\|z(x)\|)\|\Delta\theta\|$.
Thus the map from the parameters into $L^2$ is locally Lipschitz.
For a fixed input, the preactivations are absolutely continuous along the trajectory, and the derivative of an absolutely continuous scalar function vanishes almost everywhere on its zero set, so the time chain rule holds layer by layer.
Fubini's theorem allows us to interchange the almost-everywhere statements in time and input, and the $L^2$ norm of the derivative is locally bounded by a constant times $\|\dot\theta_t\|$, so integration gives the chain rule in $L^2$.
Jumps in the gates are compatible with strong measurability.
The last layer uses the features $(h_{L-1},1)$, giving exactly the operator $B$.
\end{proof}

\lead{Explicit formulas for a two-layer network.}
The input may be a square-integrable random vector in a separable real Hilbert space $\mathcal Z$.
Let $F=b+\sum_j a_j\phi_j$ with $\phi_j=[\langle w_j,z\rangle]_+$, denote the corresponding gates by $s_j$, and order the parameters as $(b,a,w)$.
Splitting the difference between two outputs into changes in the bias, the coefficients, and the features gives, on the ball of radius $M$,
\[
\begin{aligned}
\|F_\theta-F_{\tilde\theta}\|_2
&\le |b-\tilde b|+\|z\|_2
\big(\|a-\tilde a\|\,\|w\|+\|\tilde a\|\,\|w-\tilde w\|\big)\\
&\le(1+2M\|z\|_2)\|\theta-\tilde\theta\|.
\end{aligned}
\]

Here $\|w\|^2=\sum_j\|w_j\|^2$.
Testing the inner product against perturbations in each block gives
\[
J^*v=\left(\mathbb E_\mu v,\ (\mathbb E_\mu[v\phi_j])_j,\
(a_j\mathbb E_\mu[v s_j z])_j\right).
\]

The last term is a Bochner integral, with $\mathbb E_\mu\|v s_j z\|\le\|v\|_2\|z\|_2$.
The same estimates give $\|J\|\le1+2\|\theta\|\|z\|_2$.

In this example three choices of operator are available for Theorem~\ref{thm:2.1}.
The first is the usual readout block $(b,a)$.
The second is the block $(b,w)$, for which we freeze the current gates and $a$ and use $\phi_j=s_j\langle w_j,z\rangle$ to obtain $F=J_{(b,w)}(b,w)$.
The third is the entire operator $J$, using $J(b,a,0)=F$.
All three satisfy the representation and operator order requirements in Assumption~A, so the corresponding low spectral energies have the same limit superior.
In the second representation the gates depend on $w$, so one must use the extension of Theorem~\ref{thm:3.1} under Assumption~A.
Proposition~\ref{thm:4.2} verifies only the properties of a given solution.
For a general nonsmooth problem, existence requires a separate proof.

\subsection{Full-batch gradient descent in discrete time}\label{sec:4.3}

Let $\theta_{j+1}=\theta_j+\gamma_j g_j$, where $g_j=J_j^*r_j$, $\gamma_j>0$, and $\sum_j\gamma_j=\infty$.
Here $j$ indexes the iterations.
Suppose that $F_j=B_jc_j$, where $c_j$ denotes the readout coordinates and $B_j$ is the corresponding block of $J_j$, and suppose there is a constant $\kappa>0$ such that
\[
E_j-E_{j+1}\ge\kappa\gamma_j\|g_j\|^2 .
\]

If half the squared error is differentiable along the update segment with an $L_j$-Lipschitz gradient and $\gamma_j L_j\le2-\kappa$, integration along the segment gives this inequality.
Updates that cross a ReLU kink require separate verification.

\begin{theorem}\label{thm:4.3}
Set $s_j=1+\sum_{i<j}\gamma_i$ and $P_j=\mathbf{1}_{[0,a/s_j]}(B_jB_j^*)$.
Then
\[
\lim_j E_j=\limsup_j\|P_j f\|^2 .
\]
\end{theorem}

\begin{proof}
The descent condition gives $\sum\gamma_j\|g_j\|^2<\infty$.
For fixed $n<j$, the Cauchy--Schwarz inequality gives
\[
\|c_j\|\le\|c_n\|+\sqrt{s_j-s_n}\left(\sum_{i\ge n}\gamma_i\|g_i\|^2\right)^{1/2}.
\]

Taking the limits $j,n\to\infty$ in that order yields $\|c_j\|=o(\sqrt{s_j})$.
The spectral decomposition gives $\|P_jF_j\|\to0$ and $\|(I-P_j)r_j\|^2\le s_j\|g_j\|^2/a$.
Since $\gamma_j/s_j\ge\log(s_{j+1}/s_j)$, the sum of the terms on the left diverges, so there is a subsequence along which $s_j\|g_j\|^2\to0$.
In the discrete counterpart of \eqref{eq:2.2}, the estimate at all iterations gives the upper bound, and the selected subsequence gives the reverse bound.
\end{proof}

\subsection{Conclusion}\label{sec:4.4}

The spectral scale of the current features and the direction of the target jointly determine the limiting error observed along the trajectory.
Theorem~\ref{thm:4.1} shows why the exponent is unique and the limit superior is necessary, while Theorem~\ref{thm:3.1} gives a finite-time estimate.
To deduce successful training from a specified random initialization, one still needs to control how the features form.
The discrete result requires sufficient descent at each step and does not cover mini-batch noise or adaptive momentum updates.

\bibliographystyle{amsplain}
\bibliography{01-moving-spectral-threshold}

\medskip
\noindent\hyperref[contents]{Back to contents}

\end{document}